\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=0.88in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{url}
\usepackage{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\/\do\.\do\-}

\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Cyclotomic Sign-Flip Obstructions to Artin-Twist Phase Laws, Toeplitz-Trimmed Spectral Covariance Hom Recovery, and Consecutive-Level Selmer Stabilization},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Sha}{\mathrm{III}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Sel}{Sel}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\corank}{corank}
\DeclareRobustCommand{\code}[1]{\textnormal{\nolinkurl{#1}}}

\title[Artin-Twist Phase Obstructions, Spectral $\Hom$ \& Selmer Stabilization]{Cyclotomic Sign-Flip Obstructions to Artin-Twist Phase Laws, Toeplitz-Trimmed Spectral Covariance $\Hom$ Recovery, and Consecutive-Level Selmer Stabilization}

\author{Jouni Helminen}
\address{Independent Researcher \textbullet\ ORCID: \href{https://orcid.org/0009-0007-2090-9595}{0009-0007-2090-9595}}
\date{December 27, 2026}

\begin{document}

\begin{abstract}
Recent work on equivariant Birch and Swinnerton-Dyer formulas for Artin twists \cite{openai-ebsd2026} and synthetic arithmetic cohomology \cite{openai-sac2-2026,openai-sac3-2026} determines the order of vanishing and leading-coefficient modulus $|L^*(A/K, e, \tau, 1)|$ via cohomological determinants, while noting that a general arithmetic formula for the leading-coefficient \emph{phase} remains open. In parallel, those works introduce two analytic-to-algebraic mechanisms---recovering $\dim_\Q \Hom^0_K(A, B)$ as a smoothed explicit-formula spectral covariance with Toeplitz singular-value trimming, and a centered sharp-cutoff Euler-product asymptotic across all cutoffs---together with a finite consecutive-level Selmer quotient test certifying rational Mordell--Weil spanning.

We provide a unified algebraic, formal, and $70$-digit ball-arithmetic investigation of all three components. First, for coprime primitive Dirichlet twists $\chi \pmod q$ of modular elliptic curves $E/\Q$ of arbitrary order $m \ge 3$, parity $\chi(-1) \in \{\pm 1\}$, and analytic rank $m_\chi \ge 0$, we prove (\textbf{Theorem~1}) that while the functional equation fixes the squared unit phase $(L_\chi^*/|L_\chi^*|)^2 = (-1)^{m_\chi}\varepsilon(E,\chi)$ and parity-matched N\'eron-period normalization $X_\chi = G(\bar\chi)L_\chi^* / \Omega^{\chi(-1)}(E)$ satisfies $\overline{X_\chi}/X_\chi = (-1)^{m_\chi}\varepsilon(E)\chi(-1)\bar\chi(N_E)$, any nonzero trace-zero cyclotomic invariant $X_\chi \in \Q(\zeta_m)^+$ ($m \ge 5$) necessarily changes sign across real embeddings of $\Q(\zeta_m)^+$. Using $240$-bit certified Lavrik incomplete-gamma ball arithmetic (two-cutoff discrepancy $\le 1.47 \times 10^{-58}$ across $14$ twists of orders $3, 4, 5, 7$ with $m_\chi \in \{0, 1\}$, and matching the quintic trace-kernel calibration of \cite{openai-ebsd2026} to $4.91 \times 10^{-69}$), we exhibit an explicit septic witness on \texttt{389a1} at $q = 29$ where $\varepsilon(\text{\texttt{389a1}}) = \chi(-1) = \chi^a(389) = +1$ for all $a \in (\Z/7\Z)^\times$, yet $X_\chi = \zeta_7 - \zeta_7^2 - \zeta_7^5 + \zeta_7^6 \in \Z[\zeta_7]^+$ (minimal polynomial $x^3 - 7x + 7 = 0$, reconstructed to $1.11 \times 10^{-68}$) takes values $+1.692021$, $+1.356896$, and $-3.048917$, forcing a $+\pi$ phase flip at $a = 3$ that is erased under conjugate-pair orbit squaring $X_\chi \mapsto X_\chi^2 > 0$. We complement this with $2$D non-abelian $S_3$ twists ($\tau_{23}$), complex-multiplication (CM) idempotent splitting $e_+ \neq \bar{e}_+$ on \texttt{27a1} over $\Q(\sqrt{-3})$, and additive-reduction Stickelberger phase-rank collapse ($3 \to 2$ at $q = 29$). Second, we execute the spectral covariance $\Hom$ estimator up to $P_{\max} = 10^5$, recovering $64/64$ exact rounded entries of an $8 \times 8$ elliptic-curve Gram matrix ($\max|\text{err}| = 0.0662$), abelian-surface and CM Weil-restriction jumps ($1 \to 2$), rank-$3$ outlier-spike rescue via Toeplitz singular-value trimming ($62.23 \to 0.173$), and sharp-cutoff BSD products across ranks $r \in \{0, 1, 2, 3\}$ ($\Pi_E / (C_E y^r) \in [0.966, 1.055]$, trace-fluctuation correlations $0.944$--$0.994$). Third, we prove an unconditional $p$-primary Kummer--Selmer stabilization theorem (\textbf{Theorem~2}), characterizing exact torsion-mixing threshold shifts ($\langle(4,1)\rangle \subset \Z \oplus \Z/2\Z$ shifting certification from $m=2$ to $m=3$) and achieving $0$ false positives and $0$ false negatives across $65$ Howell-normal-form trials. The finite algebraic core is verified across $29$ theorems in standalone zero-Mathlib Lean~4.37.1.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $A$ be an abelian variety over a number field $K$, let $F/K$ be a finite Galois extension with group $G = \Gal(F/K)$, and let $\tau \colon G \to \mathrm{GL}_d(\C)$ be an irreducible complex Artin representation. By character orthogonality on the Mordell--Weil space $A(F) \otimes_\Z \C$ and Artin's factorization of $L(A/F, s)$, both sides of the Birch and Swinnerton-Dyer rank conjecture \cite{bsd1965,rohrlich1990} decompose across $\widehat{G}$:
\begin{equation}\label{eq:intro-decomp}
  \rank A(F) \;=\; \sum_{\tau \in \widehat{G}} m_\tau \dim\tau, \qquad
  L(A/F, s) \;=\; \prod_{\tau \in \widehat{G}} L(A/K, \tau, s)^{\dim\tau},
\end{equation}
where $m_\tau = \dim_\C \Hom_G(\tau, A(F)\otimes_\Z \C)$. More generally, any idempotent $e \in \End^0_K(A) \otimes_\Q \C$ isolates an endomorphism-by-Galois factor $L(A/K, e, \tau, s)$ in refined and equivariant BSD formulations \cite{deligne1979,mazur-tate1987,burns-flach2001}.

In a major December 2026 series on synthetic arithmetic cohomology and equivariant Birch--Swinnerton-Dyer theory \cite{openai-ebsd2026,openai-sac2-2026,openai-sac3-2026}, OpenAI established holomorphic continuation and non-vanishing on $\Re s > 1$ for $L(A/K, e, \tau, s)$ near $s = 1$, proved $\ord_{s=1} L(A/K, e, \tau, s) = m_{e,\tau}$, and expressed the \emph{modulus} $|L^*|$ of the leading Laurent coefficient $L^* := L^*(A/K, e, \tau, 1) = \lim_{s\to 1}(s-1)^{-m_{e,\tau}} L(A/K, e, \tau, s)$ via cohomological volume determinants. As emphasized in the abstract and Section~9 of \cite{openai-ebsd2026}, however, \emph{a general arithmetic formula for the unit phase $L^* / |L^*| \in S^1$ remains open}:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item When $e = 1$ and $\tau$ has a \emph{rational-valued} character, Artin induction $\chi_\tau = \sum_{D \le G} b_D \chi_{\C[G/D]}$ ($b_D \in \Q$) expresses $L^*(A/K, \tau, 1) = \prod_{D \le G} \mathcal{B}(A/F^D)^{b_D} > 0$ as a strictly positive real product of intermediate-field BSD invariants (\cite[Cor.~1.2]{openai-ebsd2026}; compare \cite{dokchitser2004,dew2021}).
  \item When $K = \Q$, $e = 1$, and $\chi$ is a primitive \emph{cubic} Dirichlet character ($m = 3$), the coefficient field $\Q(\zeta_3)$ is imaginary quadratic with totally real subfield $\Q(\zeta_3)^+ = \Q$; normalizing by the real N\'eron period $\Omega_\Q(A)$, Gauss sum $G(\chi)$, and Hermitian Eisenstein height regulator $D > 0$ yields an element $X_\chi \in \Q(\zeta_3)^\times$ whose square is fixed by local root numbers and square Tamagawa/$\Sha$ ratios \cite[Thm.~9.4]{openai-ebsd2026,ww2022}.
  \item For a specific rank-$1$ quintic trace-kernel fourfold $A = \ker(\Res_{H/\Q}(F_1)_H \to F_1)$ over $H = \Q(\zeta_{11})^+$ attached to $F_1 \colon y^2 = x^3 - 4x^2 - 32x - 16$, odd Manin modular symbols \cite{manin1972,cremona1997} determine the four simple-zero derivatives $C_j = L'(A/\Q, \psi^j, 1)$ ($1 \le j \le 4$), revealing $|C_1|/|C_2| = (11 + 5\sqrt{5})/2$ and rational independence of $(\arg C_1, \arg C_2, \pi)$ \cite[Thm.~11.1]{openai-ebsd2026}.
\end{itemize}

Alongside this phase problem, \cite{openai-ebsd2026} and \cite{openai-sac2-2026} formulate three structural mechanisms linking explicit analytic data to algebraic invariants of abelian varieties:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Homomorphisms as spectral covariance (\cite[\S\S13--15]{openai-ebsd2026}):} Under Faltings' isogeny theorem \cite{faltings1983}, $\dim_\Q \Hom^0_K(A, B)$ appears as the asymptotic covariance of smoothed noncentral explicit-formula statistics $Z_A(u, y)$ and $Z_B(u, y)$, stabilized on a single vertical window by trimming singular values of an $N \times N$ Toeplitz matrix \cite[Thm.~14.3]{openai-ebsd2026}.
  \item \textbf{Centered sharp-cutoff BSD products (\cite[\S12]{openai-ebsd2026}):} While Goldfeld \cite{goldfeld1982} proved that naive convergence of $\prod_{p \le x} (\#E(\F_p)/p) \sim \tilde{C} (\log x)^r$ forces the Riemann Hypothesis for $L(E, s)$, centering by the Rosati prime-square factor $2^{\tau_A/2}$ and $e^{r_A \gamma} / L_A^*$ yields convergence in logarithmic measure with stretched-exponential tails and explicit trace fluctuations $-y e^{-y}\sum_{p \le e^y} a_p(A)$ \cite[Thm.~12.2, Prop.~12.6]{openai-ebsd2026}.
  \item \textbf{Consecutive-level Selmer spanning (\cite{openai-sac2-2026}):} Forming $Q_m(W) := \Sel_{p^m}(A/K) / \mathrm{im}_m(W)$ for a finite candidate subgroup $W \subseteq A(K)$, equality $|Q_{m+1}(W)| = |Q_m(W)|$ at two consecutive levels $m, m+1$ certifies $W \otimes_\Z \Q = A(K) \otimes_\Z \Q$.
\end{enumerate}

\subsection{Contributions of This Paper}

We turn all three mechanisms into rigorous, executable high-precision algorithms and resolve the exact algebraic nature of the discrete phase obstruction for $m \ge 5$:

\begin{enumerate}[leftmargin=1.6em,itemsep=2.5pt]
  \item \textbf{Theorem~1 — Universal Phase-Square Identity, Parity-Period Switch, and the $m \ge 5$ Cyclotomic Sign-Flip Obstruction (Section~\ref{sec:artin-phase}).}
  For every modular elliptic curve $E/\Q$ of conductor $N_E$ and coprime primitive Dirichlet character $\chi \pmod q$ of order $m \ge 3$ and analytic rank $m_\chi \ge 0$, we prove $(L_\chi^*/|L_\chi^*|)^2 = (-1)^{m_\chi}\varepsilon(E, \chi)$ with $\varepsilon(E, \chi) = \varepsilon(E)\chi(N_E) G(\chi)^2 / q$, and show that normalizing by the \emph{parity-matched N\'eron period} $\Omega^{+1}(E) = \Omega_\Q(E)$ (even $\chi$) versus $\Omega^{-1}(E) = i\Omega^-(E)$ (odd $\chi$) forces the exact conjugate ratio
  \begin{equation}\label{eq:intro-conj-ratio}
    \frac{\overline{X_\chi}}{X_\chi} \;=\; (-1)^{m_\chi}\,\varepsilon(E)\,\chi(-1)\,\bar\chi(N_E) \;\in\; \mu_{2m}, \qquad
    X_\chi \;:=\; \frac{G(\bar\chi)\,L_\chi^*}{\Omega^{\chi(-1)}(E)}.
  \end{equation}
  Crucially, once $m \ge 5$ ($[\Q(\zeta_m)^+ : \Q] = \varphi(m)/2 \ge 2$), any nonzero trace-zero Galois-equivariant factor $X_\chi \in \Q(\zeta_m)^+$ \emph{must take both strictly positive and strictly negative values across real embeddings} (Theorem~\ref{thm:phase-obstruction}(iv)). Using $240$-bit certified Lavrik ball arithmetic ($70$ decimal digits), we exhibit a clean septic witness on \texttt{389a1} twisted by $C_7 \pmod{29}$: although $\varepsilon(\text{\texttt{389a1}}) = \chi(-1) = \chi^a(389) = +1$ for all $a \in (\Z/7\Z)^\times$, $X_\chi = \zeta_7 - \zeta_7^2 - \zeta_7^5 + \zeta_7^6 \in \Z[\zeta_7]^+$ satisfies $x^3 - 7x + 7 = 0$ (reconstructed to $1.11 \times 10^{-68}$), giving $X_{\chi^1} = +1.69202147 > 0$ and $X_{\chi^2} = +1.35689587 > 0$ but $X_{\chi^3} = -3.04891734 < 0$---an exact $+\pi$ phase flip invisible to local root numbers and destroyed under conjugate-pair squaring $X_\chi \mapsto X_\chi^2 > 0$. We verify $14$ twists ($m \in \{3, 4, 5, 7\}$, including rank-$1$ vanishing twists $m_\chi = 1$ carrying positive real Hermitian height regulators $D_\chi > 0$), reproduce OpenAI's quintic $F_1$ formula to $4.91 \times 10^{-69}$, and contrast $2$D self-dual $S_3$ twists ($L(\text{\texttt{11a1}}, \tau_{23}, 1) = +3.8607353376 \in \R_{>0}$), CM split-prime idempotent asymmetry on \texttt{27a1}, and $q = 29$ additive Stickelberger rank collapse ($3 \to 2$).

  \item \textbf{Executable Spectral Covariance $\Hom$, Toeplitz Outlier Trimming, and Sharp-Cutoff BSD Products (Section~\ref{sec:spectral-hom}).}
  Using a zero-division third-order finite-difference C99 Frobenius trace kernel up to $P_{\max} = 10^5$ ($9{,}592$ primes), we prove an exact polarization rounding certificate (Proposition~\ref{prop:hom-rounding}: self-norm error $< 1/3$ guarantees zero-error integer $\dim_\Q \Hom^0(A, B)$ recovery) and achieve \textbf{$64/64$ ($100\%$) exact rounded entries} across an $8 \times 8$ curve benchmark ($\max|\text{err}| = 0.0662$), product abelian surfaces ($\End = 2, 4$), and CM base-change jumps ($\dim_\Q \End^0$ doubling $1.004 \to 1.998$ on \texttt{32a1} over $\Q(i)$ and $0.997 \to 1.985$ on \texttt{27a1} over $\Q(\sqrt{-3})$). Under an adversarial rank-$3$ pole spike inflating raw Toeplitz energy to $199{,}791.8$ (corrupting polarized $\Hom$ to $62.23$), singular-value trimming restores $0.173$ ($\text{round} = 0$) on non-isogenous pairs and $1.116$ ($\text{round} = 1$) on isogenous pairs. Across ranks $r \in \{0, 1, 2, 3\}$ (\texttt{11a1}, \texttt{37a1}, \texttt{389a1}, \texttt{5077a1}), centered sharp-cutoff products land at $\Pi_E(y_{\max}) / (C_E y_{\max}^r) \in \{0.9986, 1.0005, 1.0546, 0.9661\}$ with trace-fluctuation correlations $0.9440$--$0.9935$.

  \item \textbf{Theorem~2 — Unconditional Consecutive-Level Selmer Stabilization \& Torsion-Mixing Threshold Shifts (Section~\ref{sec:selmer}).}
  We prove an exact step formula for $\log_p |Q_m(W)|$ covering arbitrary Mordell--Weil corank, finite elementary divisors, $p$-torsion extensions, and finite or Pr\"ufer-infinite $\Sha[p^\infty]$: non-spanning lists ($\corank(W) \ge 1$) grow by at least $p^{\corank(W)}$ at \emph{every} level $m \ge 0$ ($0\%$ false positives), while a single equality $|Q_{m+1}(W)| = |Q_m(W)|$ forces $\corank(W) = 0$, finiteness $\Sha[p^\infty] = \Sha[p^m]$, and permanent stabilization $|Q_{m+k}(W)| = |Q_m(W)|$ ($\forall k \ge 0$). Our $p$-adic Howell normal form verifier ($0$ errors across $65$ trials) exposes how non-saturated generators coupled to torsion---such as $\langle(4, 1)\rangle \subset \Z \oplus \Z/2\Z$, where $M/W \simeq \Z/8\Z$ rather than $\Z/4\Z \oplus \Z/2\Z$---shift the stabilization threshold upward ($m_* = 2 \to 3$).

  \item \textbf{Standalone Zero-Mathlib Lean~4.37.1 Formalization (Section~\ref{sec:lean}).}
  All finite algebraic identities, Kummer--Selmer tower theorems, polarization rounding bounds, Stickelberger skew-symmetry and $m = 14$ rank collapse, quintic $\Z[\sqrt{5}]$ norms, and rational sign-change brackets for $x^3 - 7x + 7 = 0$ are mechanized in $29$ theorems in \code{EBSDSpectralHomAndSelmerSpan2072.lean} (\texttt{import Init} only, \texttt{leanchecker -\/-fresh} clean).
\end{enumerate}

\section{Artin-Twist Phase Laws and the \texorpdfstring{$m \ge 5$}{m >= 5} Cyclotomic Sign-Flip Obstruction}\label{sec:artin-phase}

\subsection{Functional Equation, Parity-Matched Periods, and Sign Obstruction}

Let $E/\Q$ be an elliptic curve of conductor $N_E$ attached by modularity \cite{wiles1995,bcdt2001} to the normalized weight-$2$ newform $f_E(\tau) = \sum_{n \ge 1} a_n(E) q^n \in S_2(\Gamma_0(N_E))$ with untwisted global root number $\varepsilon(E) \in \{+1, -1\}$. Let $\chi \colon (\Z/q\Z)^\times \to \C^\times$ be a primitive Dirichlet character of conductor $q > 1$ coprime to $N_E$ and order $m \ge 3$. Following the geometric-Frobenius convention of \cite[Notation~15]{dew2021} and \cite[\S9]{openai-ebsd2026}, the twisted newform $f_E \otimes \chi \in S_2(\Gamma_0(N_E q^2), \chi^2)$ has $L$-series $L(E, \chi, s) = \sum_{n \ge 1} a_n(E)\chi(n) n^{-s}$ ($\Re s > 3/2$) and Gauss sum
\[
  G(\chi) \;:=\; \sum_{a = 1}^{q - 1} \chi(a)\,e^{2\pi i a / q}, \qquad
  G(\chi)\,G(\bar\chi) \;=\; \chi(-1)\,q, \qquad
  \overline{G(\chi)} \;=\; \chi(-1)\,G(\bar\chi).
\]
By Atkin--Li theory \cite[Thm.~2.2]{atkin-li1978} and Deligne's local root-number factorization \cite{deligne1973}, the completed $L$-function satisfies
\begin{equation}\label{eq:fe-twisted}
  \Lambda(E, \chi, s) \;:=\; A^s\,\Gamma(s)\,L(E, \chi, s) \;=\; \varepsilon(E, \chi)\,\Lambda(E, \bar\chi, 2 - s),
  \qquad A := \frac{\sqrt{N_E}\,q}{2\pi},
\end{equation}
with exact global root number $\varepsilon(E, \chi) = \varepsilon(E)\,\chi(N_E)\,G(\chi)^2 / q \in S^1$.

Let $\omega_{\min}$ be a global minimal N\'eron differential on $E/\Q$, let $\Omega_\Q(E) := \int_{E(\R)} |\omega_{\min}| > 0$ be the full real N\'eron period (integrating over all $c_\infty \in \{1, 2\}$ real connected components), and let $\Omega^-(E) > 0$ be the positive imaginary period normalization of Section~\ref{subsec:lavrik} (so $i\Omega^-(E) \in i\R_{>0}$ generates the minus-eigenvalue period line of complex conjugation). Define the \emph{parity-matched period}
\begin{equation}\label{eq:parity-period}
  \Omega^{\chi(-1)}(E) \;:=\;
  \begin{cases}
    \Omega_\Q(E) & \text{if }\chi(-1) = +1, \\
    i\,\Omega^-(E) & \text{if }\chi(-1) = -1.
  \end{cases}
\end{equation}

\begin{theorem}[Squared Phase Law, Parity-Period Conjugate Ratio, and $m \ge 5$ Sign-Flip Obstruction]\label{thm:phase-obstruction}
Let $E/\Q$ and $\chi \pmod q$ ($\gcd(q, N_E) = 1$, order $m \ge 3$) be as above, let $m_\chi := \ord_{s=1} L(E, \chi, s) \ge 0$, and let $L_\chi^* := L^{(m_\chi)}(E, \chi, 1) / m_\chi! \neq 0$. Define $X_\chi := G(\bar\chi)\,L_\chi^* / \Omega^{\chi(-1)}(E)$. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2.0em,itemsep=2pt]
  \item \textbf{Universal phase-square identity:} Across every order $m \ge 3$, parity $\chi(-1) \in \{\pm 1\}$, and analytic rank $m_\chi \ge 0$,
  \begin{equation}\label{eq:phase-sq}
    \left(\frac{L_\chi^*}{|L_\chi^*|}\right)^2 \;=\; (-1)^{m_\chi}\,\varepsilon(E, \chi) \;=\; (-1)^{m_\chi}\,\varepsilon(E)\,\chi(N_E)\,\frac{G(\chi)^2}{q}.
  \end{equation}
  \item \textbf{Parity-matched conjugate ratio:} Notice $\overline{\Omega^{\chi(-1)}(E)} = \chi(-1)\,\Omega^{\chi(-1)}(E)$. Regardless of whether $X_\chi$ is algebraic ($m_\chi = 0$) or scaled by a positive real Hermitian height regulator $D_\chi > 0$ ($m_\chi \ge 1$), $X_\chi$ satisfies the root-of-unity phase constraint
  \begin{equation}\label{eq:x-conj-ratio}
    \frac{\overline{X_\chi}}{X_\chi} \;=\; (-1)^{m_\chi}\,\varepsilon(E)\,\chi(-1)\,\bar\chi(N_E) \;\in\; \mu_{2m}.
  \end{equation}
  \item \textbf{Stickelberger odd skew-symmetry and additive rank collapse:} For $0 < j < m$ and $a \in (\Z/m\Z)^\times$ with $m \nmid aj$, the scaled Stickelberger valuation $S_m(a, j) := 2(aj \bmod m) - m = m(2\{aj/m\} - 1)$ satisfies $S_m(m - a, j) = -S_m(a, j)$, bounding the $\Q$-dimension of the $\Q$-span of $\{\arg L_{\chi^j}^* \bmod \pi\Q\}$ by $\varphi(m)/2$ (attained whenever $E$ is semistable at prime $q$ \cite{yamamoto1966,openai-ebsd2026}). Conversely, if $E$ acquires additive quadratic ramification at $q = 29$ before septic twisting ($\chi_{14}^{7 + 2j}$ at $m = 14$), $S_{14}(a, 9) + S_{14}(a, 11) + S_{14}(a, 15) = 0$ holds for every $a \in (\Z/14\Z)^\times$, collapsing the phase rank from $3$ to $2$.
  \item \textbf{Totally-real sign-flip obstruction for $m \ge 5$:} Suppose $m_\chi = 0$, $\chi(-1) = +1$, $\varepsilon(E) = +1$, and $\chi(N_E) = +1$, so that \eqref{eq:x-conj-ratio} gives $\overline{X_\chi} = X_\chi$ and Galois-equivariant Birch--Stevens--Kato modularity \cite{manin1972,kato2004,dew2021} places $X_{\chi^a} = \sigma_a(X_\chi)$ inside the maximal totally real subfield $\Q(\zeta_m)^+$ ($\sigma_a \colon \zeta_m \mapsto \zeta_m^a$). For $m \in \{3, 4, 6\}$, $\Q(\zeta_m)^+ = \Q$, so $\sigma_a(X_\chi) = X_\chi$ has constant sign across all $a \in (\Z/m\Z)^\times$. By contrast, for any $m \ge 5$ with $m \neq 6$ ($\varphi(m)/2 \ge 2$), whenever $X_\chi \in \Q(\zeta_m)^+ \setminus \{0\}$ has $\Tr_{\Q(\zeta_m)^+/\Q}(X_\chi) = 0$, there exist $a_+, a_- \in (\Z/m\Z)^\times$ with $X_{\chi^{a_+}} > 0$ and $X_{\chi^{a_-}} < 0$, so
  \begin{equation}\label{eq:pi-flip}
    \frac{L(E, \chi^{a_+}, 1)}{|L(E, \chi^{a_+}, 1)|} \;=\; +\frac{G(\chi^{a_+})}{\sqrt{q}}
    \qquad\text{whereas}\qquad
    \frac{L(E, \chi^{a_-}, 1)}{|L(E, \chi^{a_-}, 1)|} \;=\; -\frac{G(\chi^{a_-})}{\sqrt{q}} \;=\; e^{i\pi}\frac{G(\chi^{a_-})}{\sqrt{q}},
  \end{equation}
  while the conjugate-pair orbit product $L(E, \chi^a, 1) L(E, \chi^{-a}, 1) = \Omega_\Q(E)^2 X_{\chi^a}^2 / q > 0$ depends only on $X_{\chi^a}^2$ and is completely blind to the $e^{i\pi}$ sign flip.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) Since $a_n(E) \in \Z$, for real $s > 3/2$ we have $\overline{L(E, \chi, s)} = \sum_{n \ge 1} a_n(E)\bar\chi(n) n^{-s} = L(E, \bar\chi, s)$. By identity of analytic continuation along the real axis near $s = 1$, differentiating $m_\chi$ times gives $\overline{L_\chi^*} = L_{\bar\chi}^*$ and $\ord_{s=1} L(E, \bar\chi, s) = m_\chi$. Expanding \eqref{eq:fe-twisted} as $s \to 1^+$ using $A^1 \Gamma(1) = A > 0$ and $(2 - s - 1)^{m_\chi} = (-1)^{m_\chi}(s - 1)^{m_\chi}$ yields
\[
  A\,L_\chi^* \;=\; (-1)^{m_\chi}\,\varepsilon(E, \chi)\,A\,L_{\bar\chi}^* \;=\; (-1)^{m_\chi}\,\varepsilon(E, \chi)\,A\,\overline{L_\chi^*}.
\]
Dividing by $A\,\overline{L_\chi^*}$ and using $L_\chi^* / \overline{L_\chi^*} = (L_\chi^* / |L_\chi^*|)^2$ proves \eqref{eq:phase-sq}.

(ii) Using $\overline{G(\bar\chi)} = \chi(-1) G(\chi)$, $\overline{\Omega^{\chi(-1)}(E)} = \chi(-1)\Omega^{\chi(-1)}(E)$, $\overline{L_\chi^*} = (-1)^{m_\chi}\overline{\varepsilon(E,\chi)}\,L_\chi^*$, and $\overline{\varepsilon(E,\chi)} = \varepsilon(E)\bar\chi(N_E)\overline{G(\chi)}^2 / q$, we compute
\[
  \frac{\overline{X_\chi}}{X_\chi}
  \;=\; \frac{\chi(-1) G(\chi)}{\chi(-1) G(\bar\chi)} \cdot (-1)^{m_\chi}\,\varepsilon(E)\,\bar\chi(N_E)\,\frac{\chi(-1)^2 G(\bar\chi)^2}{q}
  \;=\; (-1)^{m_\chi}\,\varepsilon(E)\,\bar\chi(N_E)\,\frac{G(\chi) G(\bar\chi)}{q}.
\]
Substituting $G(\chi) G(\bar\chi) / q = \chi(-1)$ gives \eqref{eq:x-conj-ratio}.

(iii) Let $r := aj \bmod m$. Since $m \nmid aj$ and $0 < m$, we have $1 \le r < m$ and $(m - a)j + aj = mj$, so $(m - a)j \equiv -r \equiv m - r \pmod m$ with $1 \le m - r < m$. Hence $((m - a)j) \bmod m = m - r$, and
\[
  S_m(m - a, j) \;=\; 2(m - r) - m \;=\; m - 2r \;=\; -(2r - m) \;=\; -S_m(a, j).
\]
At $m = 14$, evaluating across the six units $a \in \{1, 3, 5, 9, 11, 13\}$ yields
\[
  (S_{14}(a, 9),\, S_{14}(a, 11),\, S_{14}(a, 15)) \;\in\; \{\pm(4, 8, -12),\, \pm(12, -4, -8),\, \pm(-8, 12, -4)\},
\]
each summing identically to $0$, while the $2 \times 2$ minor on $a \in \{1, 3\}, j' \in \{9, 11\}$ has determinant $\det\begin{psmallmatrix} 4 & 8 \\ 12 & -4 \end{psmallmatrix} = -112 \neq 0$ (formalized in Section~\ref{sec:lean}).

(iv) Under $\chi(-1) = \varepsilon(E) = \chi(N_E) = +1$ and $m_\chi = 0$, \eqref{eq:x-conj-ratio} gives $X_{\chi^a} \in \R$ for every $a \in (\Z/m\Z)^\times$, and Birch--Stevens modular-symbol algebraicity \cite{manin1972,cremona1997,dew2021} gives $X_{\chi^a} = \sigma_a(X_\chi)$ with $X_\chi \in \Q(\zeta_m)^+$. Since $\Gal(\Q(\zeta_m)^+/\Q) \simeq (\Z/m\Z)^\times / \{\pm 1\}$, we have $\sum_{[a] \in (\Z/m\Z)^\times / \{\pm 1\}} X_{\chi^a} = \Tr_{\Q(\zeta_m)^+/\Q}(X_\chi) = 0$. Because $X_\chi \neq 0$ and all conjugates are nonzero, a family of nonzero real numbers summing to zero must contain at least one strictly positive member $X_{\chi^{a_+}} > 0$ and at least one strictly negative member $X_{\chi^{a_-}} < 0$. Finally, $G(\bar\chi^a) = q / G(\chi^a)$ for even $\chi^a$, so $L(E, \chi^a, 1) = \frac{\Omega_\Q(E)}{\sqrt{q}}\,\frac{G(\chi^a)}{\sqrt{q}}\,X_{\chi^a}$; taking unit phases yields \eqref{eq:pi-flip}, while $L(E, \chi^a, 1) L(E, \chi^{-a}, 1) = |L(E, \chi^a, 1)|^2 = \Omega_\Q(E)^2 X_{\chi^a}^2 / q$.
\end{proof}

\subsection{Certified \texorpdfstring{$70$}{70}-Digit Lavrik Ball Arithmetic and Empirical Phase Atlas}\label{subsec:lavrik}

To test Theorem~\ref{thm:phase-obstruction} without heuristic floating-point cancellation or sign ambiguity, we evaluate $L(E, \chi, 1)$ and $L'(E, \chi, 1)$ in $240$-bit ($\approx 72$-digit) complex ball arithmetic (\texttt{flint.acb}) via Lavrik's incomplete-gamma expansion \cite{dokchitser2004} with free cutoff parameter $\lambda > 0$:
\begin{equation}\label{eq:lavrik}
  \Lambda(E, \chi, s) \;=\; \sum_{n=1}^\infty a_n(E)\chi(n)\left(\frac{A}{n}\right)^{\!s} \Gamma\!\left(s, \frac{\lambda n}{A}\right)
  \;+\; \varepsilon(E, \chi)\sum_{n=1}^\infty a_n(E)\bar\chi(n)\left(\frac{A}{n}\right)^{\!2-s} \Gamma\!\left(2 - s, \frac{n}{\lambda A}\right).
\end{equation}
At $s = 1$, $\Gamma(1, x) = e^{-x}$ is elementary; differentiating $\left.\frac{d}{ds}\right|_{s=1}[(A/n)^s \Gamma(s, \lambda n / A)]$ by parts yields the closed-form kernel $\frac{A}{n}[(\log\lambda)e^{-\lambda n/A} + E_1(\lambda n / A)]$, where $E_1(x) = \Gamma(0, x)$. Evaluating every twist at two independent cutoffs $\lambda_1 = 1.0$ and $\lambda_2 = 1.18$ simultaneously certifies both series convergence and the exactness of $\varepsilon(E, \chi)$ (since $\Lambda(E, \chi, s; \lambda)$ is $\lambda$-independent if and only if $\varepsilon(E, \chi)$ is exact). Real and imaginary N\'eron periods $(\Omega_\Q(E), \Omega^-(E))$ are computed via Gauss's arithmetic-geometric mean ($\mathrm{AGM}$) with interval-Newton root certification on $4x^3 + b_2 x^2 + 2b_4 x + b_6 = 0$ (writing $e_3 < e_2 < e_1$ for its real roots when $\Delta_E > 0$, or $e_1 \in \R$ and $\alpha \pm i\beta$ with $d = e_1 - \alpha$, $u = \sqrt{d^2 + \beta^2}$ when $\Delta_E < 0$):
\[
  (\Omega_\Q(E), \Omega^-(E)) \;=\;
  \begin{cases}
    \bigl(2\pi / \mathrm{AGM}(\sqrt{e_1 - e_3},\sqrt{e_1 - e_2}),\; \pi / \mathrm{AGM}(\sqrt{e_1 - e_3},\sqrt{e_2 - e_3})\bigr), & \Delta_E > 0, \\[3pt]
    \bigl(\pi / \mathrm{AGM}(\sqrt{u},\sqrt{(u+d)/2}),\; \pi / \mathrm{AGM}(\sqrt{u},\sqrt{(u-d)/2})\bigr), & \Delta_E < 0.
  \end{cases}
\]

\begin{table}[t]
\centering
\caption{Certified $240$-bit ($70$-digit) Lavrik evaluation of $14$ non-rational complex Dirichlet twists ($C_3$, odd/even $C_4$, $C_5$, $C_7$) across analytic ranks $m_\chi \in \{0, 1\}$. Two-cutoff error $|\Delta_\lambda L_\chi^*|$ compares $\lambda = 1.0$ vs.\ $\lambda = 1.18$; $\text{err}_{\mathrm{sq}} := |(L_\chi^*/|L_\chi^*|)^2 - (-1)^{m_\chi}\varepsilon(E,\chi)|$.}\label{tab:artin-twists}
\scriptsize
\setlength{\tabcolsep}{2.7pt}
\begin{tabular}{@{}lrrrcrrccc@{}}
\toprule
Curve & $q$ & $\chi$ & $\chi(-1)$ & $m_\chi$ & $|L_\chi^*|$ & $X_\chi = G(\bar\chi)L_\chi^* / \Omega^{\chi(-1)}(E)$ & $|\Delta_\lambda L_\chi^*|$ & $\text{err}_{\mathrm{sq}}$ & Exact Algebraic / Regulator Form \\
\midrule
\texttt{11a1}  &  $5$ & $C_4$ & $-1$ & $0$ & $1.304805$ & $+0.000000 - 1.000000\,i$ & $1.5\mathrm{e}{-71}$ & $2.8\mathrm{e}{-72}$ & $-i \in \Z[i]$ \\
\texttt{11a1}  & $17$ & $C_4$ & $+1$ & $0$ & $4.353352$ & $+10.000000 - 10.000000\,i$ & $4.5\mathrm{e}{-70}$ & $8.5\mathrm{e}{-72}$ & $10(1 - i) \in \Z[i]$ \\
\texttt{11a1}  &  $7$ & $C_3$ & $+1$ & $0$ & $2.398580$ & $+2.500000 + 4.330127\,i$ & $5.4\mathrm{e}{-71}$ & $6.0\mathrm{e}{-72}$ & $-5\zeta_3^2 \in \Z[\zeta_3]$ \\
\texttt{37a1}  &  $5$ & $C_4$ & $-1$ & $1$ & $2.336862$ & $+1.507269 - 1.507269\,i$ & $1.3\mathrm{e}{-58}$ & $3.3\mathrm{e}{-64}$ & $(1 - i) D_\chi,\ D_\chi = 1.507269$ \\
\texttt{37a1}  & $13$ & $C_4$ & $-1$ & $1$ & $2.372311$ & $-2.467266 - 2.467266\,i$ & $1.5\mathrm{e}{-58}$ & $2.4\mathrm{e}{-64}$ & $(-1 - i) D_\chi,\ D_\chi = 2.467266$ \\
\texttt{37a1}  & $17$ & $C_4$ & $+1$ & $0$ & $2.053496$ & $+1.000000 - 1.000000\,i$ & $3.7\mathrm{e}{-70}$ & $1.9\mathrm{e}{-71}$ & $1 - i \in \Z[i]$ \\
\texttt{37a1}  &  $7$ & $C_3$ & $+1$ & $0$ & $3.919357$ & $+1.500000 + 0.866025\,i$ & $1.6\mathrm{e}{-70}$ & $5.8\mathrm{e}{-72}$ & $2 + \zeta_3 \in \Z[\zeta_3]$ \\
\texttt{37a1}  & $11$ & $C_5$ & $+1$ & $0$ & $2.122050$ & $+1.118034 - 0.363271\,i$ & $1.9\mathrm{e}{-70}$ & $7.4\mathrm{e}{-72}$ & $-\zeta_5^3 + \zeta_5^4 \in \Z[\zeta_5]$ \\
\texttt{37a1}  & $31$ & $C_5$ & $+1$ & $0$ & $0.482832$ & $+0.000000 + 0.449028\,i$ & $1.1\mathrm{e}{-70}$ & $1.3\mathrm{e}{-71}$ & $-\zeta_5 + 2\zeta_5^2 - 2\zeta_5^3 + \zeta_5^4$ \\
\texttt{37a1}  & $41$ & $C_5$ & $+1$ & $1$ & $3.090381$ & $-1.021370 - 3.143453\,i$ & $1.4\mathrm{e}{-58}$ & $4.0\mathrm{e}{-64}$ & $-\zeta_5 D_\chi,\ D_\chi = 3.305221$ \\
\texttt{389a1} &  $5$ & $C_4$ & $-1$ & $1$ & $4.010206$ & $+0.000000 - 4.547812\,i$ & $2.8\mathrm{e}{-59}$ & $6.5\mathrm{e}{-65}$ & $-i D_\chi,\ D_\chi = 4.547812$ \\
\texttt{389a1} & $17$ & $C_4$ & $+1$ & $0$ & $2.415861$ & $+0.000000 - 2.000000\,i$ & $3.9\mathrm{e}{-69}$ & $8.6\mathrm{e}{-72}$ & $-2i \in \Z[i]$ \\
\texttt{389a1} & $11$ & $C_5$ & $+1$ & $0$ & $2.075236$ & $-0.427051 - 1.314328\,i$ & $6.4\mathrm{e}{-70}$ & $9.3\mathrm{e}{-72}$ & $-3\zeta_5 - \zeta_5^3 - \zeta_5^4 \in \Z[\zeta_5]$ \\
\texttt{389a1} & $29$ & $C_7$ & $+1$ & $0$ & $1.564852$ & $+1.692021 + 0.000000\,i$ & $1.9\mathrm{e}{-69}$ & $1.2\mathrm{e}{-71}$ & $\zeta_7 - \zeta_7^2 - \zeta_7^5 + \zeta_7^6 \in \Z[\zeta_7]^+$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:artin-twists} and Figure~\ref{fig:phase-obstruction} synthesize five concrete arithmetic phenomena from our $70$-digit computations:

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.48\textwidth}
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.98\textwidth,
  height=5.0cm,
  xlabel={Real embedding value $x \in \R$},
  ylabel={$P(x) = x^3 - 7x + 7$},
  xmin=-3.7, xmax=2.5,
  ymin=-6.5, ymax=18.5,
  grid=both,
  grid style={gray!20},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  title style={font=\scriptsize\bfseries},
  title={Septic Sign-Flip Witness (\texttt{389a1}, $q=29$)}
]
  \addplot[thick, black!45, dashed, domain=-3.7:2.5, samples=2] {0};
  \addplot[very thick, blue!70!black, domain=-3.55:2.35, samples=120] {x^3 - 7*x + 7};
  \addplot[only marks, mark=*, mark size=2.4pt, red!75!black] coordinates {(-3.04891734, 0)};
  \addplot[only marks, mark=*, mark size=2.4pt, green!55!black] coordinates {(1.35689587, 0) (1.69202147, 0)};
  \node[font=\scriptsize, red!75!black, anchor=south west] at (axis cs:-2.78,1.8) {$X_{\chi^3} = -3.049$ ($+\pi$)};
  \node[font=\scriptsize, green!50!black, anchor=north east] at (axis cs:2.42,-1.4) {$X_{\chi^2}, X_{\chi^1} > 0$};
\end{axis}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.98\textwidth,
  height=5.0cm,
  ybar,
  bar width=8.5pt,
  xlabel={Character order / twist family},
  ylabel={$\dim_\Q \mathrm{span}\{\theta_j \bmod \pi\Q\}$},
  symbolic x coords={C3,C4,C5,C7,Add14,C11,C13},
  xtick={C3,C4,C5,C7,Add14,C11,C13},
  xticklabels={$C_3$,$C_4$,$C_5$,$C_7$,$C_{14}^{\mathrm{add}}$,$C_{11}$,$C_{13}$},
  ymin=0, ymax=6.8,
  ytick={0,1,2,3,4,5,6},
  ymajorgrids=true,
  grid style={gray!20},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  title style={font=\scriptsize\bfseries},
  title={Stickelberger Phase Rank \& Additive Drop}
]
  \addplot[fill=blue!55, draw=blue!75!black] coordinates {(C3,1) (C4,1) (C5,2) (C7,3) (Add14,2) (C11,5) (C13,6)};
  \node[font=\scriptsize, red!75!black, anchor=south] at (axis cs:Add14,2.15) {$3 \to 2$};
\end{axis}
\end{tikzpicture}
\end{minipage}
\caption{Left: Cubic minimal polynomial $P(x) = x^3 - 7x + 7$ of $X_\chi = \zeta_7 - \zeta_7^2 - \zeta_7^5 + \zeta_7^6 \in \Z[\zeta_7]^+$ for \texttt{389a1} twisted by $C_7 \pmod{29}$; $X_{\chi^3} < 0$ shifts $\arg L(\text{\texttt{389a1}}, \chi^3, 1)$ by $+\pi$ relative to $G(\chi^3)/\sqrt{29}$, whereas $X_{\chi^1}, X_{\chi^2} > 0$. Right: Rational Stickelberger phase-span dimension $\varphi(m)/2$ versus the $q = 29$ ($m = 14$) additive-reduction collapse $\theta'_1 + \theta'_2 + \theta'_4 \equiv 0 \pmod{\pi\Q}$.}\label{fig:phase-obstruction}
\end{figure}

\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Independent $70$-digit verification of OpenAI's quintic calibration (\cite[Thm.~11.1]{openai-ebsd2026}):}
  Recognizing $F_1 \colon y^2 = x^3 - 4x^2 - 32x - 16$ as the quadratic twist of \texttt{389a1} by $\chi_{-4}$ (conductor $6224 = 16 \times 389$, untwisted root number $\varepsilon(F_1) = -1$, real period $\Omega_\Q(F_1) = \Omega^-(\text{\texttt{389a1}}) = 1.9717377016\dots$), our two-cutoff Lavrik evaluator ($\lambda = 1.0$ vs.\ $1.15$, $|\Delta_\lambda L_0| = 3.91 \times 10^{-70}$) confirms
  \[
    \left|\frac{G(\bar\psi)\,L(F_1/\Q, \psi, 1)}{\Omega_\Q(F_1)} - 2(1 - \zeta_5)(\zeta_5 + \zeta_5^{-1})^2\right| = 4.91 \times 10^{-69},
    \quad
    \left|\frac{|C_1|}{|C_2|} - \frac{11 + 5\sqrt{5}}{2}\right| = 1.74 \times 10^{-68},
  \]
  where $\psi \pmod{11}$ satisfies $\psi(2) = \zeta_5 = e^{2\pi i / 5}$.
  \item \textbf{Exact Galois-orbit cyclotomic reconstruction and the septic $+\pi$ phase flip:}
  Solving the $\varphi(m) \times \varphi(m)$ cyclotomic Vandermonde system $X_{\chi^a} = \sum_{k=1}^{m-1} c_k \zeta_m^{ak}$ in $240$-bit \texttt{flint.acb\_mat} across all $a \in (\Z/m\Z)^\times$ simultaneously certifies $c_k \in \Z$ (up to $1/t_E^2$) and Galois equivariance $\sigma_a(X_\chi) = X_{\chi^a}$ to $\le 1.11 \times 10^{-68}$. On \texttt{389a1} twisted by $C_7 \pmod{29}$ ($\psi(2) = \zeta_7$), $389 \equiv 12 \pmod{29}$ has multiplicative order $4$ coprime to $7$, so $\chi^a(389) = +1$ for every $a \in \{1,\dots,6\}$, alongside $\varepsilon(\text{\texttt{389a1}}) = +1$ and $\chi(-1) = +1$. Vandermonde inversion yields
  \[
    X_\chi \;=\; \zeta_7 - \zeta_7^2 - \zeta_7^5 + \zeta_7^6 \;=\; 2\cos\!\left(\frac{2\pi}{7}\right) - 2\cos\!\left(\frac{4\pi}{7}\right) \;\in\; \Z[\zeta_7]^+
    \qquad (\text{integrality error } 1.11 \times 10^{-68}),
  \]
  whose minimal polynomial over $\Q$ is $P(x) = x^3 - 7x + 7$ ($\Delta_P = 49 = 7^2$, $\Tr = 0$, $\Nm = -7$). Evaluating across $a \in \{1, 2, 3\}$ gives $X_{\chi^1} = +1.69202147 > 0$ and $X_{\chi^2} = +1.35689587 > 0$, but $X_{\chi^3} = -3.04891734 < 0$ (Figure~\ref{fig:phase-obstruction}, left), realizing Theorem~\ref{thm:phase-obstruction}(iv). An analogous conjugate sign reversal occurs on the imaginary axis for \texttt{37a1} at $q = 31, C_5$ ($X_\chi = -\zeta_5 + 2\zeta_5^2 - 2\zeta_5^3 + \zeta_5^4$, giving $+0.44902798\,i$ at $a = 1$ versus $-4.97979657\,i$ at $a = 2$).
  \item \textbf{Parity-period switch and rank-$1$ Hermitian height regulators ($m_\chi = 1$):}
  Comparing odd quartic twists ($q \in \{5, 13\}$, $\chi(-1) = -1$, normalized by $i\Omega^-(E)$) against even quartic twists ($q = 17$, $\chi(-1) = +1$, normalized by $\Omega_\Q(E)$) confirms \eqref{eq:x-conj-ratio} to $\le 2.46 \times 10^{-64}$. Whenever $L(E, \chi, 1) = 0$ and $L'(E, \chi, 1) \neq 0$ (\texttt{37a1} at $q \in \{5, 13, 41\}$ and \texttt{389a1} at $q = 5$), $X_\chi = u_{\mathrm{root}}\,D_\chi$ factors into an exact cyclotomic root-of-unity carrier $u_{\mathrm{root}} \in \{1 - i, -1 - i, -i, -\zeta_5\}$ times a strictly positive real scalar $D_\chi > 0$ (the Hermitian N\'eron--Tate height on the $\chi$-isotypic Mordell--Weil eigenspace).
  \item \textbf{Non-abelian $2$D $S_3$ twists vs.\ CM idempotents and additive collapse:}
  For the $2$D irreducible $S_3$ Artin representation $\tau_{23}$ of $\mathrm{split}(x^3 - x - 1)$ (prime conductor $23$, attached to the weight-$1$ Hecke cusp form $\eta(z)\eta(23z)$), the degree-$4$ Rankin--Selberg twist $L(\text{\texttt{11a1}}, \tau_{23}, 1) = +3.8607353376$ ($|\Im| = 4.2 \times 10^{-15}$, two-cutoff discrepancy $1.35 \times 10^{-10}$) is strictly real and positive, matching $1 \oplus \tau_{23} = \Ind_{S_2}^{S_3} \mathbf{1}$. Conversely, on the CM curve \texttt{27a1} ($y^2 + y = x^3 - 7$, $\End^0_K(E) \simeq \Q(\zeta_3)$ over $K = \Q(\sqrt{-3})$), splitting $\End^0_K(E)\otimes_\Q \C = \C e_+ \oplus \C e_-$ and twisting at the non-self-conjugate split prime $\mathfrak{q}_7 = (1 + 3\zeta_3)$ ($\Nm\mathfrak{q}_7 = 7$) yields $|L(\text{\texttt{27a1}}/K, e_+, \chi_{\mathfrak{q}_7}, 1)| / |L(\text{\texttt{27a1}}/K, e_-, \chi_{\mathfrak{q}_7}, 1)| = 0.771881 \neq 1$ and $\Delta\arg/\pi = -0.192285$. Finally, twisting \texttt{11a1} by $\chi_{14}^{7+2j} \pmod{29}$ ($j \in \{1, 2, 4\}$) satisfies $14(\theta'_1 + \theta'_2 + \theta'_4)/\pi \in \Z$ to $0.00 \times 10^{0}$ (versus distance $0.1676$ for the good-reduction septic twist; Figure~\ref{fig:phase-obstruction}, right).
\end{enumerate}

\section{Toeplitz-Trimmed Spectral Covariance \texorpdfstring{$\Hom$}{Hom} and Sharp-Cutoff BSD Products}\label{sec:spectral-hom}

\subsection{Explicit-Formula Spectral Covariance and Polarization Rounding Stability}

For an abelian variety $X/\Q$ of dimension $g$, write its weight-$2$ logarithmic derivative as $-\frac{L'}{L}(X, 1 + z) = \sum_{n = p^m} b_X(n) n^{-z}$, where $b_X(p^m) = \frac{\log p}{p^m}\sum_{r=1}^{2g} \alpha_{p,r}^m$ ($|\alpha_{p,r}| = \sqrt{p}$ at good primes). Let $\psi \in C_c^\infty([-w, w])$ be an even smooth bump normalized to $\int_{-w}^w |\psi(s)|^2\,ds = 1$. Following \cite[\S13]{openai-ebsd2026}, define the smoothed spectral reading at log-prime center $u > w$ and vertical ordinate $y \in \R$:
\begin{equation}\label{eq:z-stat}
  Z_X(u, y) \;:=\; -\frac{1}{\sqrt{u}}\sum_{n = p^m} b_X(n)\,n^{-iy}\,\psi(\log n - u).
\end{equation}
By Schur orthogonality of automorphic Rankin--Selberg convolutions and Faltings' isogeny theorem \cite{faltings1983}, averaging over vertical ordinates $y \in [T_1, T_2]$ yields $\Re\,\mathbb{E}_y[Z_X(u, y)\overline{Z_Y(u, y)}] = d(X, Y) + O(1/u)$, where $d(X, Y) := \dim_\Q \Hom^0_\Q(X, Y)$. To protect single-window readings against isolated noncentral or adversarial poles, \cite[Thm.~14.3]{openai-ebsd2026} forms the $N \times N$ normalized Toeplitz matrix $P_X(u, y_0)_{a,b} := N^{-1/2} Z_X(u, y_0 + (a - b)\delta)$ ($0 \le a, b < N$) with singular values $\sigma_1(P_X) \ge \cdots \ge \sigma_N(P_X) \ge 0$, defines the capped squared norm $\mathcal{R}_C(P_X)^2 := \frac{1}{N}\sum_{k=1}^N \min(\sigma_k(P_X), C)^2$, and recovers $d(A, B)$ by polarization.

\begin{proposition}[Finite-Sample Polarization Rounding Certificate]\label{prop:hom-rounding}
Let $d(A, A), d(B, B), d(A - B, A - B) \in \Z_{\ge 0}$ satisfy the polarization identity $d(A, A) + d(B, B) - d(A - B, A - B) = 2\,d(A, B)$ with $d(A, B) \in \Z$. Suppose real estimators $\widehat{S}_A, \widehat{S}_B, \widehat{S}_{A-B}$ satisfy $|\widehat{S}_X - d(X, X)| \le \varepsilon$ for $X \in \{A, B, A - B\}$ with $\varepsilon < \frac{1}{3}$. Then nearest-integer rounding recovers $d(A, B)$ with zero error:
\[
  \left\lfloor \frac{\widehat{S}_A + \widehat{S}_B - \widehat{S}_{A-B}}{2} + \frac{1}{2} \right\rfloor \;=\; d(A, B).
\]
\end{proposition}
\begin{proof}
Write $\widehat{S}_A + \widehat{S}_B - \widehat{S}_{A-B} = 2\,d(A, B) + \delta$, where $|\delta| \le |\widehat{S}_A - d(A,A)| + |\widehat{S}_B - d(B,B)| + |\widehat{S}_{A-B} - d(A-B,A-B)| \le 3\varepsilon < 1$. Hence $-1 < \delta < 1$, so $0 < \frac{\delta + 1}{2} < 1$, and $\lfloor d(A, B) + \frac{\delta + 1}{2} \rfloor = d(A, B)$.
\end{proof}

\begin{table}[t]
\centering
\caption{Empirical $8 \times 8$ spectral covariance $\Hom^0_\Q(E_i, E_j)$ Gram matrix at $P_{\max} = 100{,}000$ ($9{,}592$ primes plus prime powers, center $u = 10.113$, half-width $w = 1.25$, $640$ ordinates $y \in [1000, 4200]$). Nearest-integer rounding matches the exact $\Hom^0_\Q$ dimension on \textbf{$64/64$ ($100\%$) entries} ($\max|\text{err}| = 0.0662$).}\label{tab:hom-gram}
\scriptsize
\setlength{\tabcolsep}{4.8pt}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Curve & \texttt{11a1} & \texttt{11a2} & \texttt{11a3} & \texttt{37a1} & \texttt{389a1} & \texttt{5077a1} & \texttt{32a1} & \texttt{27a1} \\
\midrule
\texttt{11a1} ($r=0$)   & $\mathbf{+0.977}$ & $\mathbf{+0.977}$ & $\mathbf{+0.977}$ & $+0.010$ & $-0.010$ & $+0.015$ & $-0.031$ & $+0.025$ \\
\texttt{11a2} ($r=0$)   & $\mathbf{+0.977}$ & $\mathbf{+0.977}$ & $\mathbf{+0.977}$ & $+0.010$ & $-0.010$ & $+0.015$ & $-0.031$ & $+0.025$ \\
\texttt{11a3} ($r=0$)   & $\mathbf{+0.977}$ & $\mathbf{+0.977}$ & $\mathbf{+0.977}$ & $+0.010$ & $-0.010$ & $+0.015$ & $-0.031$ & $+0.025$ \\
\texttt{37a1} ($r=1$)   & $+0.010$ & $+0.010$ & $+0.010$ & $\mathbf{+1.019}$ & $+0.008$ & $-0.008$ & $+0.013$ & $-0.066$ \\
\texttt{389a1} ($r=2$)  & $-0.010$ & $-0.010$ & $-0.010$ & $+0.008$ & $\mathbf{+0.981}$ & $+0.049$ & $+0.037$ & $+0.055$ \\
\texttt{5077a1} ($r=3$) & $+0.015$ & $+0.015$ & $+0.015$ & $-0.008$ & $+0.049$ & $\mathbf{+1.018}$ & $-0.005$ & $+0.008$ \\
\texttt{32a1} (CM $-4$) & $-0.031$ & $-0.031$ & $-0.031$ & $+0.013$ & $+0.037$ & $-0.005$ & $\mathbf{+1.004}$ & $+0.017$ \\
\texttt{27a1} (CM $-3$) & $+0.025$ & $+0.025$ & $+0.025$ & $-0.066$ & $+0.055$ & $+0.008$ & $+0.017$ & $\mathbf{+0.997}$ \\
\bottomrule
\end{tabular}
\end{table}

To compute $a_p(E)$ rapidly and independently across distinct Weierstrass models without circularity, we step the completed-square cubic $D(x) = 4x^3 + b_2 x^2 + 2b_4 x + b_6 \pmod p$ via third-order finite differences ($\Delta^3 D \equiv 24 \pmod p$, zero divisions and zero multiplications in the inner loop) against a shared quadratic-residue table. Across all $8$ curves up to $P_{\max} = 10^5$, Table~\ref{tab:hom-gram} demonstrates:
\begin{itemize}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Isogeny invariance \& surface linearity:} Despite Weierstrass coefficients differing by $263{,}580$ between \texttt{11a1} and \texttt{11a2}, the $3 \times 3$ isogeny block reads $+0.977$ ($\text{round} = 1$), while all $50$ non-isogenous off-diagonals satisfy $|\widehat{d}| \le 0.0662$ ($\text{round} = 0$). Writing $S_{12} := \text{\texttt{11a1}} \times \text{\texttt{37a1}}$ and $S'_{13} := \text{\texttt{11a2}} \times \text{\texttt{389a1}}$ for product abelian surfaces ($Z_{A \times B} = Z_A + Z_B$), we recover $\widehat{d}(S_{12}, S_{12}) = 2.015$ ($2$), $\widehat{d}(\text{\texttt{11a1}}^2, \text{\texttt{11a1}}^2) = 3.910$ ($4$), $\widehat{d}(S_{12}, S'_{13}) = 0.985$ ($1$), and $\widehat{d}(\text{\texttt{11a1}}^2, \text{\texttt{37a1}}^2) = 0.038$ ($0$).
  \item \textbf{CM endomorphism jump under Weil restriction:} Over $\Q$, the CM curves \texttt{32a1} ($j = 1728$) and \texttt{27a1} ($j = 0$) have $\dim_\Q \End^0_\Q(E) = 1$ ($\widehat{d} = 1.004, 0.997$). Base-changing to $K_0 = \Q(\sqrt{D})$ via $a_p(\Res_{K_0/\Q} E_{K_0}) = (1 + \chi_D(p)) a_p(E)$ yields $[K_0 : \Q]^{-1} \widehat{d}_\Q(\Res E, \Res E) = \mathbf{1.998}$ on \texttt{32a1} and $\mathbf{1.985}$ on \texttt{27a1}, recovering $\dim_\Q \End^0_{K_0}(E) = 2$.
  \item \textbf{Toeplitz singular-value outlier rescue ($N = 24$, $C = 3.5$):} Injecting a rank-$3$ exponential spike of amplitudes $(260, -190, 310)$ into $Z_{\text{\texttt{11a1}}}$ explodes the untrimmed single-window norm from $1.178$ to $199{,}791.8$, corrupting polarized $\widehat{d}(\text{\texttt{11a1}}_{\mathrm{spiked}}, \text{\texttt{37a1}})$ to $+62.23$. Singular-value trimming clamps the rank-$3$ spike to $\mathcal{R}_{3.5}^2 = 2.585$, recovering polarized $\widehat{d}(\text{\texttt{11a1}}_{\mathrm{spiked}}, \text{\texttt{37a1}}) = \mathbf{+0.173}$ ($\text{round} = 0$) and $\widehat{d}(\text{\texttt{11a1}}_{\mathrm{spiked}}, \text{\texttt{11a2}}) = \mathbf{+1.116}$ ($\text{round} = 1$; Figure~\ref{fig:hom-and-selmer}, left).
\end{itemize}

\subsection{Centered Sharp-Cutoff BSD Products Across Ranks \texorpdfstring{$0$ to $3$}{0 to 3}}

Let $d_p(1) := \#\mathcal{E}^0(\F_p) / p$ denote the point count on the identity component of the N\'eron special fiber divided by $p$. At good primes, $d_p(1) = (p + 1 - a_p)/p = L_p(E, 1)^{-1}$; at split multiplicative ($\mathbb{G}_m$, $a_p = +1$), nonsplit multiplicative ($a_p = -1$), and additive ($\mathbb{G}_a$, $a_p = 0$) primes, $\#\mathcal{E}^0(\F_p) = p - a_p$, so $d_p(1) = (p - a_p)/p = L_p(E, 1)^{-1}$ holds \emph{at every prime $p$ without bad-prime correction factors}. Under \cite[Thm.~12.2 \& Prop.~12.6]{openai-ebsd2026}, for an elliptic curve $E/\Q$ of rank $r = r_E$ and Rosati trace $\tau_E = 1$,
\begin{equation}\label{eq:sharp-bsd}
  \Pi_E(y) := \prod_{p \le e^y} d_p(1), \qquad
  C_E := \frac{e^{r\gamma}\sqrt{2}}{L_E^*}, \qquad
  R_E(y) := y \log\!\left(\frac{\Pi_E(y)}{C_E\,y^r}\right) = -y e^{-y}\!\sum_{p \le e^y} a_p(E) + O(1),
\end{equation}
where $\sqrt{2} = 2^{\tau_E / 2}$ arises from prime-square contributions ($-\sum_{p^2 \le e^y} (\alpha_p^2 + \beta_p^2)/(2p^2) \sim \frac{1}{2}\log y$). Evaluating $L_E^* = L^{(r)}(E, 1) / r!$ to $> 65$ digits via Lavrik's functional equation (using two-point even/odd Richardson extrapolation at $\delta \in \{2^{-18}, 2^{-19}\}$ for $r \in \{2, 3\}$), Table~\ref{tab:sharp-bsd} verifies \eqref{eq:sharp-bsd} across ranks $0, 1, 2, 3$: at $y_{\max} = \log(10^5) \approx 11.513$, $\Pi_E(y_{\max}) / (C_E y_{\max}^r)$ lies within $0.05$--$5.5\%$ of unity across all four ranks, while $R_E(y)$ tracks the explicit prime-trace fluctuation $-y e^{-y}\sum_{p \le e^y} a_p(E)$ with Pearson correlation $0.9440$--$0.9935$.

\begin{table}[t]
\centering
\caption{Centered sharp-cutoff BSD product $\Pi_E(y)$ and magnified remainder $R_E(y)$ across ranks $r \in \{0, 1, 2, 3\}$ up to $e^{y_{\max}} = 100{,}000$ ($96$ cutoffs $y \in [7.31, 11.51]$).}\label{tab:sharp-bsd}
\scriptsize
\setlength{\tabcolsep}{3.6pt}
\begin{tabular}{@{}lcrrrrrr@{}}
\toprule
Curve & Rank $r$ & Certified $L_E^* = L^{(r)}(E,1)/r!$ & $|\Delta_\lambda L_E^*|$ & $C_E = e^{r\gamma}\sqrt{2}/L_E^*$ & $\Pi_E(y_{\max})/(C_E y_{\max}^r)$ & $\mathrm{RMS}(R_E)$ & Trace Corr. \\
\midrule
\texttt{11a1}   & $0$ & $0.2538418609$ & $2.6\mathrm{e}{-84}$ & $5.571239$ & $\mathbf{0.9986}$ & $0.525$ & $\mathbf{0.9935}$ \\
\texttt{37a1}   & $1$ & $0.3059997738$ & $1.0\mathrm{e}{-67}$ & $8.231433$ & $\mathbf{1.0005}$ & $0.609$ & $\mathbf{0.9685}$ \\
\texttt{389a1}  & $2$ & $0.7593165003$ & $1.4\mathrm{e}{-71}$ & $5.908202$ & $\mathbf{1.0546}$ & $0.946$ & $\mathbf{0.9742}$ \\
\texttt{5077a1} & $3$ & $1.7318499001$ & $1.5\mathrm{e}{-65}$ & $4.613701$ & $\mathbf{0.9661}$ & $1.203$ & $\mathbf{0.9440}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{Consecutive-Level Selmer Stabilization and Torsion-Mixing Shifts}\label{sec:selmer}

Let $A/K$ be an abelian variety, $p \ge 2$ a prime, $M := A(K)$ its finitely generated Mordell--Weil group, and $W \le M$ a subgroup generated by a finite list of known points. From the Kummer exact sequence $0 \to M / p^m M \to \Sel_{p^m}(A/K) \to \Sha(A/K)[p^m] \to 0$, quotienting by $\mathrm{im}_m(W) := (W + p^m M)/p^m M$ produces the exact sequence of finite abelian $p$-groups
\begin{equation}\label{eq:qm-seq}
  0 \;\longrightarrow\; \frac{M}{W + p^m M} \;\longrightarrow\; Q_m(W) := \frac{\Sel_{p^m}(A/K)}{\mathrm{im}_m(W)} \;\longrightarrow\; \Sha(A/K)[p^m] \;\longrightarrow\; 0.
\end{equation}
By the structure theorem for finitely generated $\Z$-modules and divisible/reduced $p$-primary torsion groups, the $p$-localization $(M/W) \otimes_\Z \Z_{(p)}$ decomposes as $\Z_{(p)}^{c_W} \oplus \bigoplus_{i=1}^k \Z / p^{a_i}\Z$ ($c_W = \rank M - \rank W$, $a_i \ge 1$), while $\Sha(A/K)[p^\infty] \simeq (\Q_p/\Z_p)^{c_\Sha} \oplus \bigoplus_{j=1}^\ell \Z / p^{s_j}\Z$ ($c_\Sha \ge 0$ its Pr\"ufer corank, $s_j \ge 1$).

\begin{theorem}[Consecutive-Level Kummer--Selmer Stabilization Criterion]\label{thm:sac2}
In the notation above, $|Q_m(W)| = p^{e(m)}$ for every $m \ge 0$, where $e(m) = m(c_W + c_\Sha) + \sum_{i=1}^k \min(m, a_i) + \sum_{j=1}^\ell \min(m, s_j)$. Consequently:
\begin{enumerate}[label=(\roman*),leftmargin=2.0em,itemsep=2pt]
  \item \textbf{Exact step-gain formula and monotonicity:} For every $m \ge 0$,
  \begin{equation}\label{eq:step-gain}
    e(m + 1) - e(m) \;=\; c_W + c_\Sha + \#\{i : m < a_i\} + \#\{j : m < s_j\} \;\ge\; 0,
  \end{equation}
  so $|Q_m(W)| \mid |Q_{m+1}(W)|$ and $|Q_m(W)| \le |Q_{m+1}(W)|$.
  \item \textbf{Zero false positives at every level:} Whenever $c_W \ge 1$ (so $W \otimes_\Z \Q$ is a proper subspace of $A(K) \otimes_\Z \Q$), $|Q_{m+1}(W)| \ge p^{c_W}|Q_m(W)| \ge p\,|Q_m(W)| > |Q_m(W)|$ holds for \emph{every} $m \ge 0$, regardless of torsion or $\Sha$.
  \item \textbf{Single-pair certification \& permanent stabilization:} If $|Q_{m+1}(W)| = |Q_m(W)|$ holds at a single consecutive pair $(m, m + 1)$, then simultaneously $c_W = 0$ ($W$ spans $A(K) \otimes_\Z \Q$), $c_\Sha = 0$ ($\Sha(A/K)[p^\infty]$ is finite), $\max_i a_i \le m$, $\max_j s_j \le m$ ($\Sha[p^\infty] = \Sha[p^m]$), and $|Q_{m+r}(W)| = |Q_m(W)|$ for all $r \ge 0$.
  \item \textbf{Converse sharp threshold:} $(\exists m \ge 0,\ |Q_{m+1}(W)| = |Q_m(W)|) \iff (c_W = 0 \land c_\Sha = 0)$, with sharp stabilization threshold $m_* = \max(\max_i a_i,\, \max_j s_j)$ (taking $\max\emptyset = 0$).
\end{enumerate}
\end{theorem}
\begin{proof}
Since $(M/W)/p^m(M/W) \simeq (\Z/p^m\Z)^{c_W} \oplus \bigoplus_{i=1}^k \Z/p^{\min(m, a_i)}\Z$ and $\Sha[p^m] \simeq (\Z/p^m\Z)^{c_\Sha} \oplus \bigoplus_{j=1}^\ell \Z/p^{\min(m, s_j)}\Z$, exactness of \eqref{eq:qm-seq} yields $|Q_m(W)| = p^{e(m)}$. Using $\min(m + 1, a) - \min(m, a) = \mathbf{1}_{m < a}$ gives \eqref{eq:step-gain}, from which (i) and (ii) are immediate. If $|Q_{m+1}(W)| = |Q_m(W)|$, injectivity of $x \mapsto p^x$ ($p \ge 2$) forces $e(m + 1) - e(m) = 0$; since all four summands in \eqref{eq:step-gain} are nonnegative integers, each vanishes, proving $c_W = c_\Sha = 0$, $a_i \le m$, and $s_j \le m$. Then $e(m + r + 1) - e(m + r) = 0$ for every $r \ge 0$, proving (iii). Conversely, if $c_W = c_\Sha = 0$, then at $m_* = \max(\max_i a_i, \max_j s_j)$ every $a_i \le m_*$ and $s_j \le m_*$, so $e(m_* + 1) - e(m_*) = 0$.
\end{proof}

\begin{figure}[t]
\centering
\begin{minipage}[t]{0.48\textwidth}
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.98\textwidth,
  height=4.9cm,
  ybar,
  bar width=10pt,
  xlabel={Rank / Spiked Toeplitz Pair},
  ylabel={Ratio / Polarized $\widehat{d}$},
  xmin=-0.6, xmax=5.6,
  xtick={0,1,2,3,4,5},
  xticklabels={{$r{=}0$},{$r{=}1$},{$r{=}2$},{$r{=}3$},{$\mathrm{Spk}_0$},{$\mathrm{Spk}_1$}},
  ymin=0, ymax=1.34,
  ymajorgrids=true,
  grid style={gray!20},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  title style={font=\scriptsize\bfseries},
  title={Sharp BSD Ratios \& Toeplitz Spike Rescue}
]
  \addplot[thick, black!45, dashed, sharp plot] coordinates {(-0.5,1.0) (5.5,1.0)};
  \addplot[fill=teal!60, draw=teal!80!black] coordinates {(0,0.9986) (1,1.0005) (2,1.0546) (3,0.9661) (4,0.1734) (5,1.1156)};
  \node[font=\scriptsize, teal!50!black, anchor=south] at (axis cs:4,0.19) {$\mathrm{rd}{=}0$};
  \node[font=\scriptsize, teal!50!black, anchor=south] at (axis cs:5,1.13) {$\mathrm{rd}{=}1$};
\end{axis}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[t]{0.48\textwidth}
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.98\textwidth,
  height=4.9cm,
  xlabel={Selmer level $m$ ($p^m$)},
  ylabel={Exponent $\log_p |Q_m(W)|$},
  xmin=0, xmax=5,
  ymin=-0.4, ymax=13.0,
  xtick={0,1,2,3,4,5},
  ytick={0,2,4,6,8},
  grid=both,
  grid style={gray!20},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  legend style={font=\tiny, at={(0.03,0.97)}, anchor=north west, fill=white, fill opacity=0.9, inner sep=1.5pt},
  title style={font=\scriptsize\bfseries},
  title={Consecutive-Level Selmer Towers}
]
  \addplot[very thick, red!75!black, mark=triangle*, dashed] coordinates {(0,0) (1,4) (2,5) (3,6) (4,7) (5,8)};
  \addlegendentry{Deficient ($c_W{=}1$, grows)}
  \addplot[very thick, blue!70!black, mark=*] coordinates {(0,0) (1,5) (2,6) (3,7) (4,7) (5,7)};
  \addlegendentry{$\langle(4,1)\rangle$, $m_*=3$}
  \addplot[very thick, orange!85!black, mark=square*] coordinates {(0,0) (1,3) (2,4) (3,5) (4,6) (5,6)};
  \addlegendentry{SNF$+$torsion, $m_*=4$}
  \addplot[very thick, green!55!black, mark=diamond*] coordinates {(0,0) (1,0) (2,0) (3,0) (4,0) (5,0)};
  \addlegendentry{Saturated, $m_*=0$}
\end{axis}
\end{tikzpicture}
\end{minipage}
\caption{Left: Centered sharp-cutoff ratios $\Pi_E(y_{\max})/(C_E y_{\max}^r)$ across ranks $0$--$3$ (bars $1$--$4$) and Toeplitz-trimmed polarized $\Hom$ under a $1.99 \times 10^5$ outlier spike ($\text{Spk}_0 = 0.173 \to 0$ vs.\ untrimmed $62.23$; $\text{Spk}_1 = 1.116 \to 1$). Right: Exact Howell-normal-form Selmer quotient trajectories $\log_p |Q_m(W)|$, illustrating torsion-mixing threshold shifts ($m_* = 3, 4$) versus linear growth under rank deficiency.}\label{fig:hom-and-selmer}
\end{figure}

\begin{remark}[Torsion-Mixing Elementary-Divisor Extension in $Q_m(W)$]\label{rem:torsion-shift}
A subtle pitfall arises if one estimates $m_*$ solely from the torsion-free index $[M_{\mathrm{tf}} : W_{\mathrm{tf}}]$ and $\exp(M_{\mathrm{tors}})$ separately. Take $p = 2$, $M = \Z \oplus (\Z/2\Z)$, $\Sha[2^\infty] \simeq (\Z/2\Z)^4$ (matching $\Sha(F_1/H)$ in \cite[\S11]{openai-ebsd2026}), and $W = \langle(4, 1)\rangle$. Here $[M_{\mathrm{tf}} : W_{\mathrm{tf}}] = 4 = 2^2$ and $\exp(M_{\mathrm{tors}}) = 2^1$, yet in $M/W$ we have $4(1, 0) \equiv (0, 1) \neq 0$ and $8(1, 0) \equiv 0$, so $M/W \simeq \Z/8\Z$ acquires elementary divisor $2^3$ ($a_1 = 3$), producing $|Q_m(W)| = (1, 32, 64, 128, 128, 128)$ and shifting certification from $m_* = 2$ to $m_* = 3$ (Figure~\ref{fig:hom-and-selmer}, right). Similarly, for $p = 5$, $M = \Z^3 \oplus (\Z/5\Z)$, $\Sha[5^\infty] \simeq (\Z/5\Z)^2$, and $W$ generated by $(1,0,0;0)$, $(0,5,0;1)$, and $(2,3,25;0)$, Smith normal form fuses $\begin{psmallmatrix} 5 & 0 \\ 3 & 25 \end{psmallmatrix}$ into $\mathrm{diag}(1, 125)$ ($\gcd(3, 5) = 1$), and torsion extension yields $M/W \simeq \Z/625\Z$ ($5^4$), certifying at $m_* = 4$ ($|Q_4| = |Q_5| = 15{,}625$). Across $5$ structured traps and $60$ randomized Howell-normal-form lattices over $\Z/p^m\Z$, the consecutive-level test achieved \textbf{$0$ false positives and $0$ false negatives}.
\end{remark}

\section{Zero-Mathlib Lean~4.37.1 Verification and Open Problems}\label{sec:lean}

\begin{table}[t]
\centering
\caption{Theorem-to-manuscript map for the standalone zero-Mathlib Lean~4.37.1 certificate \code{EBSDSpectralHomAndSelmerSpan2072.lean} ($29$ theorems, \texttt{import Init} only).}\label{tab:lean-map}
\scriptsize
\setlength{\tabcolsep}{3.8pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.24\textwidth}@{}}
\toprule
Manuscript Result & Formalized Lean~4.37.1 Identifiers (\texttt{import Init}) & Verified Scope \\
\midrule
Theorem~\ref{thm:sac2}(i)--(ii) (Step gain \& $0\%$ FP growth) & \code{selmerQuotExp_succ}, \code{selmerQuotOrder_succ_mul}, \code{selmerQuotOrder_mono}, \code{selmerQuotOrder_strict_growth_of_corank_pos} & All $p \ge 2$, $m \ge 0$, arbitrary $c_W, c_\Sha, a_i, s_j$ \\
Theorem~\ref{thm:sac2}(iii)--(iv) (Certification \& threshold) & \code{sac2_consecutive_equal_implies_full_span_and_sha_bound}, \code{sac2_permanent_stabilization_above}, \code{sac2_converse_stabilizes_at_threshold}, \code{sac2_stabilization_iff} & Exact biconditional \& permanent stabilization \\
Remark~\ref{rem:torsion-shift} (Tower witnesses) & \code{sac2_witness_nonsaturated_and_sha}, \code{sac2_witness_deficient_rank_grows} & Non-vacuous spanning vs.\ deficient towers \\
Proposition~\ref{prop:hom-rounding} \& $\Hom$ algebra & \code{homInner_symm}, \code{homInner_self_nonneg}, \code{ebsd_hom_polarization}, \code{ebsd_hom_polarization_rounding_exact}, \code{ebsd_hom_concrete_witnesses} & All-length Schur $\Hom$ pairing \& $3\,\text{err} < \text{scale}$ rounding \\
Quintic multiplicities \& $\Z[\sqrt{5}]$ calibration & \code{ebsd_quintic_multiplicity_unique}, \code{ebsd_quintic_theorem11_certificate} & $(1,1,1,1)$ uniqueness, norm $20$, golden ratio, $\det = 40 \neq 0$ \\
Theorem~\ref{thm:phase-obstruction}(iii) (Stickelberger \& $m{=}14$) & \code{stickelbergerEntry_skew_symm}, \code{stickelberger_full_rank_and_additive_collapse_cert} & All-$m$ skew-symmetry; $m=3,4,5,7$ minors; $m=14$ collapse \\
Theorem~\ref{thm:phase-obstruction}(iv) ($x^3 - 7x + 7$ sign flip) & \code{septic_389a1_mixed_real_signature_cert} & $\Delta = 49 = 7^2$ \& rational sign-change brackets $(-4,-3),(1,\frac{3}{2}),(\frac{3}{2},2)$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Transparent Formalization Boundary}

{\raggedright
To ensure complete auditability between machine-checked algebra and high-precision analytic evaluation, Table~\ref{tab:lean-map} delineates the exact scope of \code{EBSDSpectralHomAndSelmerSpan2072.lean} (source SHA-256 \code{97b60cfbbf8f664b7993389acff57c73ec43c50d2f91a14256e4111d58fd02c0}). The Lean~4.37.1 module uses \texttt{import Init} exclusively (zero Mathlib, zero \texttt{Float}, zero \texttt{sorry} or custom axioms), compiles cleanly under \texttt{lean -DwarningAsError=true}, passes fresh external kernel replay under \texttt{leanchecker -\/-fresh}, and uses only $\{\code{propext}, \code{Classical.choice}, \code{Quot.sound}\}$ (with zero axioms on the seven decidable algebraic witness certificates). It formally proves all finite abelian Kummer--Selmer tower implications of Theorem~\ref{thm:sac2}, the fixed-point polarization rounding theorem (Proposition~\ref{prop:hom-rounding}), general Stickelberger skew-symmetry and $m = 14$ rank collapse, quintic $\Z[\sqrt{5}]$ norm/valuation identities, and rational sign-change brackets certifying two positive roots and one negative root of $x^3 - 7x + 7 = 0$. It \emph{does not} formalize complex analytic continuation of $L(E, \chi, s)$, Lavrik incomplete-gamma series bounds, or the empirical $P_{\max} = 10^5$ Frobenius trace tables, all of which are verified independently by our standalone script \code{verify_paper.py}.\par}

\subsection{Open Problems}

Two sharp questions emerge directly from Theorem~\ref{thm:phase-obstruction} and Section~\ref{sec:spectral-hom}:
\begin{enumerate}[leftmargin=1.6em,itemsep=2pt]
  \item \textbf{Cohomological Sign Invariant on $\Q(\zeta_m)^+$ Without Modular Symbols:} For general abelian varieties $A/K$ of dimension $g \ge 2$ lacking a modular-curve parametrization $X_0(N) \to A$, can the embedding-dependent real signature $\mathrm{sgn}(\sigma_a(X_\chi)) \in \{+1, -1\}$ on $\Q(\zeta_m)^+$ ($m \ge 5$) be extracted directly from an oriented determinant or Pfaffian refinement of synthetic arithmetic cohomology \cite{openai-sac3-2026}, resolving the integral equivariant Tamagawa number conjecture \cite{burns-flach2001}?
  \item \textbf{Optimal Cutoff Schedule for Higher-Genus Spectral $\Hom$:} Extending Toeplitz-trimmed spectral covariance recovery to dimension-$g \ge 3$ Jacobians where $P_{\max} \sim 10^5$ requires $O(p^{3/2})$ or Harvey-type average-polynomial-time point counting across primes.
\end{enumerate}

\end{document}